\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{lmodern,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathmorphing}
\usepackage{quantikz}
\usepackage{braket}
\usepackage{booktabs,array,tabularx}
\usepackage[dvipsnames,table]{xcolor}

\definecolor{Verdigris}{HTML}{1F7A73}    % cross-references to sections, equations and results
\definecolor{Byzantium}{HTML}{702963}    % citations in the main text
\definecolor{BurntSienna}{HTML}{B5532A}  % doi, arXiv and url links in the references
\definecolor{Prussian}{HTML}{1D3D6E}     % table of contents
\definecolor{Mist}{HTML}{F3F1F8}         % figure shading
\definecolor{Celadon}{HTML}{E8F3EE}      % table shading

\usepackage[colorlinks=true,linkcolor=Verdigris,citecolor=Byzantium,urlcolor=BurntSienna,
            breaklinks=true,hyperfootnotes=false,pdftitle={Exact Duality for Representations of Finite Groups, with an Application to Quantum Lightning},
            pdfauthor={Pouya Golmohammadi}]{hyperref}
\usepackage{doi}

\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\usepackage[font=small,labelfont=bf]{caption}
\numberwithin{equation}{section}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{\setlength{\itemsep}{1pt}}{}{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\crefname{mainthm}{Theorem}{Theorems}

\newcommand{\why}[1]{\text{\small (#1)}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathop{\mathbb{E}}}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Unitary}{U}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\Id}{I}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\fnorm}[1]{\left\lVert #1 \right\rVert_{F}}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\poly}{\mathrm{poly}}

\newcommand{\Ghat}{\widehat{G}}
\newcommand{\irr}[1]{\varrho_{#1}}
\newcommand{\dimirr}[1]{d_{#1}}
\newcommand{\QFT}{\mathrm{QFT}_{G}}
\newcommand{\Lreg}{L}
\newcommand{\Rreg}{\mathsf{R}}
\newcommand{\unif}{\ket{u_{G}}}
\newcommand{\Pl}[1]{\mathrm{Pl}_{#1}}
\newcommand{\cp}[1]{\mathrm{cp}(#1)}
\newcommand{\wone}[1]{w_{1}(#1)}

\newcommand{\Hs}{\mathcal{H}}
\newcommand{\As}{\mathcal{A}}
\newcommand{\Vs}{\mathcal{V}}
\newcommand{\Wsp}{\mathcal{W}}
\newcommand{\W}[2]{W_{#1,#2}}
\newcommand{\Pib}[2]{\Pi_{#1,#2}}
\newcommand{\Piiso}[1]{\Pi_{#1}}
\newcommand{\bvec}[3]{\ket{\psi_{#1,#2,#3}}}
\newcommand{\bbra}[3]{\bra{\psi_{#1,#2,#3}}}
\newcommand{\reg}[1]{\mathsf{#1}}

\newcommand{\CR}{C_{R}}
\newcommand{\Mfw}[1]{M_{#1}}
\newcommand{\Rbw}[1]{R_{#1}}
\newcommand{\Aop}[3]{A_{#1,#2}(#3)}
\newcommand{\Tov}[3]{T_{#1,#2}(#3)}
\newcommand{\Qov}[3]{Q_{#1,#2}(#3)}
\newcommand{\Qst}[3]{Q^{\star}_{#1,#2}(#3)}
\newcommand{\Fid}[3]{F_{#1,#2}(#3)}
\newcommand{\Tbar}[1]{\overline{T}(#1)}
\newcommand{\Qbar}[1]{\overline{Q}(#1)}
\newcommand{\Ftwo}[1]{\overline{F^{2}}(#1)}
\newcommand{\Pval}{P_{\mathrm{val}}}
\newcommand{\Pinv}{P_{\mathrm{inv}}}
\newcommand{\leak}[2]{\eta_{#1}(#2)}
\newcommand{\dist}[1]{\delta_{1}(#1)}
\newcommand{\phican}[2]{\ket{\phi^{\mathrm{can}}_{#1,#2}}}

\newcommand{\Alg}{\mathfrak{A}}
\newcommand{\mmv}[3]{g_{#1,#2}(#3)}
\newcommand{\Gram}[1]{\mathsf{G}_{#1}}
\newcommand{\Law}{\mathscr{L}}

\newcommand{\Chal}[1]{\mathcal{C}_{#1}}
\newcommand{\Adv}[2]{\mathrm{Adv}^{\mathrm{#1}}(#2)}
\newcommand{\Vq}[2]{V_{#1}(#2)}
\newcommand{\cG}[2]{c_{#1}(#2)}
\newcommand{\TA}{\mathcal{T}_{\!\mathsf{A}}}
\newcommand{\Nz}[1]{\mathcal{N}_{#1}}

\begin{document}
\begin{center}
{\LARGE Exact Duality for Representations of Finite Groups, with an Application to Quantum Lightning\par}
\vspace{8pt}
{\large Pouya Golmohammadi\textsuperscript{\hyperlink{fn:author}{$\ast$}}\par}
\end{center}
% affiliation and contact as an unnumbered footnote at the bottom of page 1
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\hypertarget{fn:author}{\mbox{}}\hspace{-1.2em}$^{\ast}$\,LMU Munich, \href{mailto:gpouya19@gmail.com}{\nolinkurl{gpouya19@gmail.com}}}
\endgroup
\vspace{2pt}
\begin{abstract}
Implementing a unitary representation of a finite group and extracting its Fourier labels are known to be approximately equivalent tasks. We show that they are exactly equivalent when implementations are scored by a gauge-invariant two-point overlap. A canonical one-query circuit extracts each irreducible block with squared fidelity equal to this overlap. Conversely, every extraction defines an exact representation whose two-point overlap equals the extraction’s squared fidelity, apart from an explicit leak on trivial blocks. We also prove that the canonical circuit is minimax optimal among one-query algorithms. Under a one-point promise, a single query incurs exactly a square in the worst case.

As an application to quantum lightning from group actions, the reduction from preaction indistinguishability to preaction hardness becomes an exact chain. The baseline of the resulting distinguisher is the commuting probability of the group, which no test with the same input can beat, and the loss of the chain is optimal among one-call reductions in a natural model.
\end{abstract}

{\hypersetup{linkcolor=Prussian}\setcounter{tocdepth}{1}\small\tableofcontents}

\section{Introduction}\label{sec:intro}
%==========================================================================

Let a finite group $G$ act on a quantum system through a unitary representation $S$, the \emph{target}. In this work, we aim to study the two associated tasks that are attached to it. To \emph{implement} $S$ is to apply $S(g)$ controlled on a register that holds $g$. On the other hand, in extraction, we map each irreducible block of $S$ to a register that names its type, the \emph{label}, and a register that records the position inside the block, the \emph{index}. For the swap of two states, implementing refers to the act of swapping, while extracting means distinguishing $\ket{x}+\ket{y}$ from $\ket{x}-\ket{y}$, and Aaronson, Atia and Susskind showed that the two are equivalent \cite{AAS20}. In a seminal work, Bostanci, Nehoran and Zhandry extended the equivalence to all finite groups \cite{BNZ25}. In their construction, an implementation gives an extraction with one query through a circuit built from the quantum Fourier transform. They also demonstrate that extraction can be used to achieve an implementation through a circuit that utilizes both the quantum Fourier transform and its inverse just once. The losses in both cases are either a square factor or a constant factor. Furthermore, they utilized duality to base quantum lightning on group actions.

In this paper, we show that the losses disappear when implementations are scored by a different figure of merit. The usual measure, the \emph{one-point overlap} $Q$, compares $R(g)$ with $S(g)$ at each group element. It changes when $R$ is followed by a fixed unitary $U_{0}$, a change that is harmless for every purpose of extraction, and this sensitivity produces all the squares. The \emph{two-point overlap}
\begin{equation}\label{eq:intro-T}
\Tov{\mu}{i}{R}=\frac{1}{\dimirr{\mu}}\,\E_{g,h\in G}\tr\Bigl(\Pib{\mu}{i}\,S(h^{-1}g)\,R(g)^{\dagger}R(h)\Bigr)
\end{equation}
compares $R(g)^{\dagger}R(h)$ with $S(h^{-1}g)$ and is invariant under $R\mapsto U_{0}R$. With it the duality is an identity.

\subsection{Results}\label{sec:results}

\begin{mainthm}[exact duality; \cref{thm:A}]\label{mthm:A}
For every implementation $R$, the canonical one-query extraction $\Mfw{R}$ satisfies $\Fid{\mu}{i}{\Mfw{R}}^{2}=\Tov{\mu}{i}{R}$ on every block. For every extraction $M$, the canonical implementation $\Rbw{M}$ is an exact representation with $\Tov{\mu}{i}{\Rbw{M}}=\Fid{\mu}{i}{M}^{2}+\delta_{\mu,1}\leak{i}{M}$, where the leak $\leak{i}{M}\ge0$ is the weight that $M$ sends from a trivial block to label strings that encode no representation.
\end{mainthm}

It should be noted that we have placed no hypothesis on $R$. It need not be close to a homomorphism; it may leave the target subspace, and it may entangle its ancillas. As special cases we recover the Aaronson--Atia--Susskind duality with equality in both directions (\cref{cor:aas}), and we determine the exact loss of the reverse direction under the amplitude hypothesis of \cite{BNZ25}, which is $2\varepsilon(2-\varepsilon)$ and is attained (\cref{thm:bnz510}).

\begin{mainthm}[optimality and the intrinsic square; \cref{thm:B,thm:onepoint}]\label{mthm:B}
Let the target sit at an unknown place in the working space, and let $d$ be the dimension of a block. The best squared fidelity that a one-query algorithm can guarantee on all implementations with $T\ge\delta$ is $\max(\delta,1/d^{2})$, attained by the canonical circuit. Under the weaker promise that the one-point overlap, optimised over gauges, is at least $\delta$, the best value is $\max(\delta^{2},1/d^{2})$, even with inverse queries, copies of the target state and the reflection about it.
\end{mainthm}

The squares that appear in one-point bounds are therefore a property of the promise and not of the circuit. The cryptographic application concerns the preaction $g*x\mapsto gh^{-1}*x$ of a group action, the commuting probability $\cp{G}$ of $G$, and the Plancherel weight $\wone{G}$ of its linear characters.

\begin{mainthm}[exact lightning reduction; \cref{thm:advantages,thm:610,thm:onecall}]\label{mthm:E}
An in-place implementation $R$ of the preaction yields a one-query distinguisher for the two challenger branches of \cite{BNZ25} whose advantage is exactly $\Tbar{R}$ minus a baseline of at most $\cp{G}$, and this baseline is the Helstrom limit of its input. Hence preaction indistinguishability with advantage $\delta<\frac34$ implies $\Tbar{R}\le\cp{G}+(1-\wone{G})\delta$ for every efficient in-place implementation, and among reductions that call the implementation once and otherwise use only operations commuting with the preaction, this loss is optimal.
\end{mainthm} On the way we separate three figures of merit for preaction adversaries, which coincide for exact algorithms but not in general (\cref{prop:611} and \cref{tab:611}).

\paragraph{Techniques and related work.} The canonical circuits are special cases of the constructions of Bostanci, Nehoran and Zhandry \cite[Section~5]{BNZ25}, and the new ingredient is the figure of merit. \Cref{mthm:A} is then a computation with Schur orthogonality that never uses a property of $R$. The forward circuit is the isometry of Vidick's proof of the Gowers--Hatami theorem \cite{GH17,CS17} followed by a Fourier transform, and both circuits are instances of generalised phase estimation \cite{Harrow05}, efficient whenever the Fourier transform is \cite{MRR03}. The upper bounds of \cref{mthm:B} rest on one mechanism. A Haar-random embedding and a Haar-random left gauge make the average output of every algorithm an affine function of one moment of the instances, and a hidden unitary of prescribed trace depolarises this moment with a weight fixed by the promise. The test states and the reflection in \cref{mthm:B} are the resources of the quantum Goldreich--Levin theorem \cite{AC02}. The optimality in \cref{mthm:E} transports the same ensemble to the right index of the regular representation, where the forward circuit's competitor, a guess worth $1/\dimirr{\lambda}^{2}$, becomes the subtracted baseline.

\section{Preliminaries}\label{sec:prelim}
%==========================================================================

\paragraph{Groups and the Fourier transform.} Throughout, $G$ is a finite group and $\E_{g}$ denotes the uniform average over $g\in G$. The set $\Ghat$ labels the irreducible representations of $G$ up to equivalence, and for each $\lambda\in\Ghat$ we fix a unitary representative $\irr{\lambda}\colon G\to\Unitary(\dimirr{\lambda})$. The label $1$ denotes the trivial representation. Schur orthogonality \cite[Section~2.2]{Serre77} states that
\begin{equation}\label{eq:schur}
\E_{g\in G}\,\conj{\irr{\lambda}(g)_{ij}}\,\irr{\mu}(g)_{kl}=\frac{\delta_{\lambda\mu}\,\delta_{ik}\,\delta_{jl}}{\dimirr{\lambda}},
\qquad
\sum_{\lambda\in\Ghat}\dimirr{\lambda}^{2}=\abs{G}.
\end{equation}
The Fourier space has the orthonormal basis $\ket{\lambda,a,b}$ with $1\le a,b\le\dimirr{\lambda}$. We call $a$ the \emph{first index} and $b$ the \emph{second index}. The quantum Fourier transform is
\begin{equation}\label{eq:qft}
\QFT\ket{g}=\sum_{\lambda\in\Ghat}\ \sum_{a,b=1}^{\dimirr{\lambda}}\sqrt{\frac{\dimirr{\lambda}}{\abs{G}}}\ \conj{\irr{\lambda}(g)_{ba}}\ \ket{\lambda,a,b}.
\end{equation}
It is unitary by \eqref{eq:schur}, and it maps the uniform superposition $\unif=\abs{G}^{-1/2}\sum_{g}\ket{g}$ to $\ket{1,1,1}$. The left and right regular representations act by $\Lreg(h)\ket{g}=\ket{hg}$ and $\Rreg(h)\ket{g}=\ket{gh^{-1}}$. A short computation with the homomorphism property gives
\begin{equation}\label{eq:translations}
\QFT\,\Lreg(h)\,\QFT^{\dagger}=\bigoplus_{\lambda}\Id\otimes\conj{\irr{\lambda}(h)},
\qquad
\QFT\,\Rreg(h)\,\QFT^{\dagger}=\bigoplus_{\lambda}\irr{\lambda}(h)\otimes\Id,
\end{equation}
where the first tensor factor acts on the first index. The \emph{Plancherel measure} is $\Pl{G}(\lambda)=\dimirr{\lambda}^{2}/\abs{G}$.

\paragraph{Targets.} The working space is $\Hs\otimes\As$, with an ancilla register $\As$ that starts in $\ket{0}$. A subspace $\Vs\subseteq\Hs$ carries an exact unitary representation $S$ of $G$, the \emph{target}. It decomposes into irreducible blocks, each with an orthonormal basis adapted to $\irr{\mu}$,
\begin{equation}\label{eq:blocks}
\Vs=\bigoplus_{\mu\in\Ghat}\ \bigoplus_{i=1}^{m_{\mu}}\W{\mu}{i},
\qquad
S(g)\bvec{\mu}{i}{j}=\sum_{k=1}^{\dimirr{\mu}}\irr{\mu}(g)_{kj}\,\bvec{\mu}{i}{k}.
\end{equation}
We identify $\bvec{\mu}{i}{j}$ with $\bvec{\mu}{i}{j}\otimes\ket{0}_{\As}$, write $\Pib{\mu}{i}$ for the projector onto the block and $\Piiso{\mu}=\sum_{i}\Pib{\mu}{i}$ for the isotypic projector, and extend $S$ by the identity to the orthogonal complement of $\Vs\otimes\ket{0}$. For a quantity $X_{\mu,i}$ defined block by block, its \emph{Plancherel average} is $\overline{X}=\sum_{\mu,i}(\dimirr{\mu}/\dim\Vs)\,X_{\mu,i}$.

\paragraph{Implementations and extractions.} An \emph{implementation} is an arbitrary map $R\colon G\to\Unitary(\Hs\otimes\As)$, accessed through the controlled unitary $\CR=\sum_{g}\ket{g}\bra{g}\otimes R(g)$. An \emph{extraction} is a unitary $M$ from $\Hs\otimes\As$ to three registers, a label register $\reg{\Lambda}$ with basis $\Ghat$, an index register $\reg{K}$ with basis $\{1,\dots,\max_{\lambda}\dimirr{\lambda}\}$, and a junk register $\reg{J}$. It is \emph{ideal} on the block $(\mu,i)$ if $M\bvec{\mu}{i}{j}=\ket{\mu}\ket{j}\ket{\phi_{\mu,i}}$ for all $j$, with a junk vector $\ket{\phi_{\mu,i}}$ that does not depend on $j$ \cite[Definition~4.23]{BNZ25}.

\begin{definition}[canonical circuits]\label{def:circuits}
The \emph{forward circuit} of an implementation $R$ is the isometry
\begin{equation}\label{eq:forward}
\Mfw{R}\ket{\psi}=(\QFT\otimes\Id)\,\CR\,\bigl(\unif\otimes\ket{\psi}\bigr).
\end{equation}
Its output $\ket{\lambda,a,b}$ is read as label $\lambda$ and index $a$, and the second index $b$ joins the working space in the junk. The \emph{backward circuit} of an extraction $M$ is
\begin{equation}\label{eq:backward}
\Rbw{M}(g)=M^{\dagger}D(g)M,
\qquad
D(g)=\sum_{\lambda\in\Ghat}\ket{\lambda}\bra{\lambda}\otimes\irr{\lambda}(g)\otimes\Id_{\reg{J}},
\end{equation}
where $\irr{\lambda}(g)$ acts on the span of $\ket{1},\dots,\ket{\dimirr{\lambda}}$ in $\reg{K}$ and as the identity on the remaining index values.
\end{definition}

\begin{figure}[t]
\centering
\begin{tabular}{@{}c@{\hspace{0.9cm}}c@{}}
$\vcenter{\hbox{\begin{quantikz}[row sep={0.95cm,between origins}, column sep=0.36cm]
\lstick{$\ket{1,1,1}$} & \gate{\QFT^{\dagger}} & \ctrl{1} & \gate{\QFT} & \rstick{$\ket{\lambda}\ket{a}\ket{b}$}\\
\lstick{$\ket{\psi}\ket{0}_{\As}$} & & \gate{R(g)} & & \rstick{junk}
\end{quantikz}}}$
&
$\vcenter{\hbox{\begin{quantikz}[row sep={0.95cm,between origins}, column sep=0.36cm]
\lstick{$\ket{g}$} & & \ctrl{1} & & \rstick{$\ket{g}$}\\
\lstick{$\ket{\psi}\ket{0}_{\As}$} & \gate{M} & \gate{D(g)} & \gate{M^{\dagger}} &
\end{quantikz}}}$
\\[6pt]
{\small (a) forward circuit $\Mfw{R}$} & {\small (b) backward circuit $\Rbw{M}$}
\end{tabular}
\caption{The canonical circuits of \cref{def:circuits}. The gate $D(g)$ applies $\irr{\lambda}(g)$ to the index register conditioned on the label $\lambda$.}
\label{fig:circuits}
\end{figure}

The backward circuit is an exact representation for every $M$, because $D$ is one and conjugation by $M$ preserves products. The gate $D(g)$ is implemented by appending a second index in the state $\ket{1}$, applying $\QFT^{\dagger}$, the right translation $\Rreg(g)$ and $\QFT$, by \eqref{eq:translations}. This is the gadget of \cite{Jordan08} used in \cite[Section~5.1]{BNZ25}. The convention \eqref{eq:qft} is chosen so that
\begin{equation}\label{eq:archetype-def}
\Mfw{S}\bvec{\mu}{i}{j}=\ket{\mu}\ket{j}\otimes\phican{\mu}{i},
\qquad
\phican{\mu}{i}=\frac{1}{\sqrt{\dimirr{\mu}}}\sum_{k=1}^{\dimirr{\mu}}\ket{k}\bvec{\mu}{i}{k},
\end{equation}
which places the extracted index in the first index register. The junk vector $\phican{\mu}{i}$ is the \emph{canonical archetype} of \cite[Theorem~5.1]{BNZ25}.

\paragraph{Figures of merit.} For an implementation $R$ and a block $(\mu,i)$ we define the \emph{twirl average}, the \emph{two-point overlap} and the \emph{one-point overlap} by
\begin{equation}\label{eq:TQ}
\begin{gathered}
\Aop{\mu}{i}{R}=\E_{g\in G}R(g)S(g)^{\dagger}\Pib{\mu}{i},\\
\Tov{\mu}{i}{R}=\frac{1}{\dimirr{\mu}}\fnorm{\Aop{\mu}{i}{R}}^{2},
\qquad
\Qov{\mu}{i}{R}=\frac{1}{\dimirr{\mu}}\tr\bigl(\Pib{\mu}{i}\Aop{\mu}{i}{R}\bigr).
\end{gathered}
\end{equation}
The one-point overlap is the quantity used in \cite{BNZ25}. By cyclicity of the trace it equals $\dimirr{\mu}^{-1}\E_{g}\tr(\Pib{\mu}{i}S(g)^{\dagger}R(g)\Pib{\mu}{i})$. For an extraction $M$ the \emph{blockwise Uhlmann fidelity} is
\begin{equation}\label{eq:F}
\Fid{\mu}{i}{M}=\frac{1}{\dimirr{\mu}}\norm{v_{\mu,i}(M)},
\qquad
v_{\mu,i}(M)=\sum_{j=1}^{\dimirr{\mu}}\bigl(\bra{\mu}\bra{j}\otimes\Id_{\reg{J}}\bigr)\,M\,\bvec{\mu}{i}{j}\ \in\ \reg{J}.
\end{equation}

\begin{lemma}[basic properties]\label{lem:onetwo}
For every implementation $R$, every block $(\mu,i)$ and every unitary $U_{0}$, the two-point overlap satisfies $0\le\Tov{\mu}{i}{R}\le1$ and $\Tov{\mu}{i}{U_{0}R}=\Tov{\mu}{i}{R}$. Moreover $\abs{\Qov{\mu}{i}{R}}^{2}\le\Tov{\mu}{i}{R}$, with equality if and only if $\Aop{\mu}{i}{R}$ is a multiple of $\Pib{\mu}{i}$, and $\Qov{\mu}{i}{R}=\Tov{\mu}{i}{R}$ if $R$ is a representation.
\end{lemma}

\begin{proof}
Write $\Pi=\Pib{\mu}{i}$, $d=\dimirr{\mu}$ and $A=\Aop{\mu}{i}{R}$. Since $A=A\Pi$, the Frobenius norm is a sum over the adapted basis $\psi_{j}=\bvec{\mu}{i}{j}$, and
\begin{align*}
\fnorm{A}^{2}=\sum_{j=1}^{d}\norm{A\psi_{j}}^{2}
&\le\sum_{j=1}^{d}\Bigl(\E_{g\in G}\norm{R(g)S(g)^{\dagger}\psi_{j}}\Bigr)^{2}
&&\why{triangle inequality}\\
&=d
&&\why{$R(g)S(g)^{\dagger}$ is unitary}.
\end{align*}
This proves $T\le1$. The twirl average transforms as $\Aop{\mu}{i}{U_{0}R}=U_{0}A$, which leaves the Frobenius norm unchanged. For the inequality, the Cauchy--Schwarz inequality for the Hilbert--Schmidt inner product gives
\begin{equation*}
\abs{\tr(\Pi A)}\ \le\ \fnorm{\Pi}\,\fnorm{A}\ =\ \sqrt{d}\ \fnorm{A},
\end{equation*}
with equality exactly when $A$ is a multiple of $\Pi$. Dividing by $d$ and squaring gives $\abs{Q}^{2}\le T$. Finally, let $R$ be a representation. Expanding the Frobenius norm,
\begin{align*}
\fnorm{A}^{2}
&=\E_{g,h\in G}\tr\bigl(\Pi\,S(g)R(g)^{\dagger}R(h)S(h)^{\dagger}\,\Pi\bigr)
&&\why{definition of $A$}\\
&=\E_{g,k\in G}\tr\bigl(\Pi\,S(g)\,R(k)S(k)^{\dagger}\,S(g)^{\dagger}\,\Pi\bigr)
&&\why{$h=gk$ and $R(g)^{\dagger}R(gk)=R(k)$}\\
&=\E_{k\in G}\tr\bigl(\Pi\,R(k)S(k)^{\dagger}\,\Pi\bigr)=\tr(\Pi A)
&&\why{$S(g)$ commutes with $\Pi$, cyclicity}.
\end{align*}
Dividing by $d$ gives $T=Q$.
\end{proof}

The gauge invariance of $T$ and its absence for $Q$ is the heart of the matter. If $U_{0}$ is traceless on a block, or maps $\Vs\otimes\ket{0}$ to an orthogonal subspace, then $R=U_{0}S$ has $\Tov{\mu}{i}{R}=1$, because $\Aop{\mu}{i}{R}=U_{0}\Pib{\mu}{i}$, but $\Qov{\mu}{i}{R}=0$. Such an implementation agrees with the target up to a fixed unitary on its output, and \cref{mthm:A} shows that it is extracted perfectly.

\begin{lemma}[$F^{2}$ is an entanglement fidelity]\label{lem:uhlmann}
Let $\reg{Ref}$ be a reference register of dimension $\dimirr{\mu}$, and put
\begin{equation}\label{eq:Omega-Phi}
\ket{\Omega}=\frac{1}{\sqrt{\dimirr{\mu}}}\sum_{j=1}^{\dimirr{\mu}}\ket{j}_{\reg{Ref}}\bvec{\mu}{i}{j},
\qquad
\ket{\Phi}=\frac{1}{\sqrt{\dimirr{\mu}}}\sum_{j=1}^{\dimirr{\mu}}\ket{j}_{\reg{Ref}}\ket{\mu}_{\reg{\Lambda}}\ket{j}_{\reg{K}}.
\end{equation}
Let $\rho$ be the reduced state of $(\Id\otimes M)\ket{\Omega}$ on the reference, label and index registers. Then $\Fid{\mu}{i}{M}^{2}=\bra{\Phi}\rho\ket{\Phi}$. In particular $\Fid{\mu}{i}{M}\le1$, with equality exactly when $M$ is ideal on the block.
\end{lemma}

\begin{proof}
Contracting $(\Id\otimes M)\ket{\Omega}$ with $\bra{\Phi}$ forces the two copies of the reference index to agree, so
\begin{equation*}
\bigl(\bra{\Phi}\otimes\Id_{\reg{J}}\bigr)(\Id\otimes M)\ket{\Omega}=\frac{1}{\dimirr{\mu}}\sum_{j}\bigl(\bra{\mu}\bra{j}\otimes\Id\bigr)M\bvec{\mu}{i}{j}=\frac{v_{\mu,i}(M)}{\dimirr{\mu}}.
\end{equation*}
The squared norm of the left side is $\bra{\Phi}\rho\ket{\Phi}$, and the squared norm of the right side is $\Fid{\mu}{i}{M}^{2}$ by \eqref{eq:F}. The bound $F\le1$ is the Cauchy--Schwarz inequality for the unit vectors $(\Id\otimes M)\ket{\Omega}$ and $\ket{\Phi}\otimes v_{\mu,i}/\norm{v_{\mu,i}}$. It is an equality exactly when the first is a product $\ket{\Phi}\otimes\ket{\chi}$, which is the ideal case.
\end{proof}

\Cref{lem:uhlmann} is Uhlmann's theorem \cite{Uhlmann76} for a pure target. Together with \cref{lem:onetwo} it shows that both figures of merit are fidelities with value $1$ exactly at the ideal objects.

\section{The Exact Duality}\label{sec:duality}

In circuits the label and index registers are registers of qubits, so they contain strings that encode no pair $(\lambda,a)$ with $a\le\dimirr{\lambda}$. The backward circuit must act on such strings somehow, and the gadget behind $D(g)$ acts on them as the identity.

\begin{definition}[valid labels and the leak]\label{def:valid}
A basis string $\ket{\lambda}\ket{a}$ of $\reg{\Lambda}\otimes\reg{K}$ is \emph{valid} if $\lambda$ encodes an irreducible representation and $1\le a\le\dimirr{\lambda}$, and \emph{invalid} otherwise. We write $\Pval$ and $\Pinv=\Id-\Pval$ for the corresponding projectors, and we let $D(g)$ act as the identity on invalid strings. For a trivial block, which has dimension one, the \emph{leak} of an extraction is
\begin{equation}\label{eq:leak}
\leak{i}{M}=\norm{(\Pinv\otimes\Id_{\reg{J}})\,M\,\bvec{1}{i}{1}}^{2}\ \in\ [0,1].
\end{equation}
\end{definition}

\begin{theorem}[exact duality]\label{thm:A}
For every implementation $R$, every extraction $M$ and every block $(\mu,i)$,
\begin{align}
\Fid{\mu}{i}{\Mfw{R}}^{2}&=\Tov{\mu}{i}{R},\label{eq:A-forward}\\
\Tov{\mu}{i}{\Rbw{M}}&=\Fid{\mu}{i}{M}^{2}+\delta_{\mu,1}\,\leak{i}{M}.\label{eq:A-backward}
\end{align}
The forward circuit makes one query to $\CR$ and none to its inverse, and uses two quantum Fourier transforms. The controlled backward circuit makes one query to $M$ and one to $M^{\dagger}$, and uses two quantum Fourier transforms and one controlled group multiplication.
\end{theorem}

The proof of \eqref{eq:A-forward} rests on a closed form of the output of the forward circuit. The query maps $\unif\otimes\ket{\psi}$ to $\abs{G}^{-1/2}\sum_{g}\ket{g}\otimes R(g)\ket{\psi}$, and expanding $\QFT\ket{g}$ by \eqref{eq:qft} gives
\begin{equation}\label{eq:forward-output}
\Mfw{R}\ket{\psi}=\sum_{\lambda\in\Ghat}\ \sum_{a,b=1}^{\dimirr{\lambda}}\ket{\lambda,a,b}\otimes\sqrt{\dimirr{\lambda}}\ \E_{g\in G}\ \conj{\irr{\lambda}(g)_{ba}}\ R(g)\ket{\psi}.
\end{equation}
In particular, the forward circuit never produces an invalid label.

\begin{proof}[Proof of \eqref{eq:A-forward}]
Write $\psi_{j}=\bvec{\mu}{i}{j}$, $d=\dimirr{\mu}$ and $A=\Aop{\mu}{i}{R}$. We first compute the Uhlmann vector of \eqref{eq:F},
\begin{align*}
v_{\mu,i}(\Mfw{R})
&=\sum_{j=1}^{d}\bigl(\bra{\mu}\bra{j}\otimes\Id\bigr)\Mfw{R}\,\psi_{j}\\
&=\sqrt{d}\ \sum_{b=1}^{d}\ket{b}\otimes\E_{g\in G}R(g)\Bigl(\sum_{j=1}^{d}\conj{\irr{\mu}(g)_{bj}}\,\psi_{j}\Bigr)
&&\why{by \eqref{eq:forward-output}}\\
&=\sqrt{d}\ \sum_{b=1}^{d}\ket{b}\otimes\E_{g\in G}R(g)S(g)^{\dagger}\psi_{b}
&&\why{by \eqref{eq:blocks} and unitarity of $\irr{\mu}$}\\
&=\sqrt{d}\ \sum_{b=1}^{d}\ket{b}\otimes A\,\psi_{b}
&&\why{$\Pib{\mu}{i}\psi_{b}=\psi_{b}$}.
\end{align*}
The vectors $\ket{b}\otimes A\psi_{b}$ are orthogonal, because their first factors are. Hence
\begin{align*}
\Fid{\mu}{i}{\Mfw{R}}^{2}
=\frac{\norm{v_{\mu,i}(\Mfw{R})}^{2}}{d^{2}}
&=\frac{1}{d}\sum_{b=1}^{d}\norm{A\psi_{b}}^{2}
&&\why{orthogonality}\\
&=\frac{1}{d}\fnorm{A}^{2}
&&\why{$A=A\Pib{\mu}{i}$}\\
&=\Tov{\mu}{i}{R}
&&\why{by \eqref{eq:TQ}}.
\qedhere
\end{align*}
\end{proof}

The proof uses no property of $R$, not even unitarity, which is needed only to make $\Mfw{R}$ an isometry. It also identifies the optimal junk. The first computation shows that $v_{\mu,i}(\Mfw{R})=\dimirr{\mu}\,(\Id\otimes A)\phican{\mu}{i}$, so the Uhlmann-optimal junk is the \emph{dressed archetype} $(\Id\otimes A)\phican{\mu}{i}$, normalised. If the output is compared with the undressed archetype $\phican{\mu}{i}$ instead, as in \cite[Theorem~5.8]{BNZ25}, the same computation and \eqref{eq:archetype-def} show that the overlap is the one-point overlap,
\begin{equation}\label{eq:archetype}
\bra{\phi^{\mathrm{can}}_{\mu,i}}(\Id\otimes A)\phican{\mu}{i}
=\frac{1}{\dimirr{\mu}}\sum_{k=1}^{\dimirr{\mu}}\bbra{\mu}{i}{k}\,A\,\bvec{\mu}{i}{k}
=\Qov{\mu}{i}{R}.
\end{equation}
This comparison therefore measures the Plancherel average of $\Rea\Qov{\mu}{i}{R}$, while the fidelity of the same circuit is $\Tov{\mu}{i}{R}^{1/2}\ge\abs{\Qov{\mu}{i}{R}}$ by \cref{lem:onetwo}.

For the backward direction we average the representation $D$ against the adapted basis and let Schur orthogonality collapse the sum.

\begin{lemma}[Schur collapse]\label{lem:collapse}
For every extraction $M$, every block $(\mu,i)$ and every $1\le b\le\dimirr{\mu}$,
\begin{equation}\label{eq:collapse}
\Aop{\mu}{i}{\Rbw{M}}\,\bvec{\mu}{i}{b}=M^{\dagger}\Bigl(\frac{1}{\dimirr{\mu}}\ket{\mu,b}\otimes v_{\mu,i}(M)\ +\ \delta_{\mu,1}\,(\Pinv\otimes\Id)\,M\,\bvec{1}{i}{1}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Write $\psi_{j}=\bvec{\mu}{i}{j}$ and split the output of $M$ into its valid and invalid parts,
\begin{equation*}
M\psi_{j}=\sum_{\lambda\in\Ghat}\ \sum_{a=1}^{\dimirr{\lambda}}\ket{\lambda,a}\otimes r_{j}^{\lambda,a}\ +\ \iota_{j},
\qquad
\iota_{j}=(\Pinv\otimes\Id)\,M\psi_{j}.
\end{equation*}
As in the proof of \eqref{eq:A-forward},
\begin{align*}
\Aop{\mu}{i}{\Rbw{M}}\psi_{b}
&=M^{\dagger}\ \E_{g\in G}\sum_{j=1}^{\dimirr{\mu}}\conj{\irr{\mu}(g)_{bj}}\ D(g)\,M\psi_{j}
&&\why{by \eqref{eq:backward} and \eqref{eq:blocks}}\\
&=M^{\dagger}\ \E_{g\in G}\sum_{j=1}^{\dimirr{\mu}}\conj{\irr{\mu}(g)_{bj}}\Bigl(\sum_{\lambda}\sum_{a,a'}\irr{\lambda}(g)_{a'a}\,\ket{\lambda,a'}\otimes r_{j}^{\lambda,a}+\iota_{j}\Bigr)
&&\why{action of $D(g)$}.
\end{align*}
We now average over $g$. Schur orthogonality \eqref{eq:schur} gives
\begin{equation*}
\E_{g\in G}\conj{\irr{\mu}(g)_{bj}}\,\irr{\lambda}(g)_{a'a}=\frac{\delta_{\lambda\mu}\,\delta_{ba'}\,\delta_{ja}}{\dimirr{\mu}},
\qquad
\E_{g\in G}\conj{\irr{\mu}(g)_{bj}}=\delta_{\mu,1}\,\delta_{b1}\,\delta_{j1}.
\end{equation*}
The first identity keeps only $\lambda=\mu$, $a'=b$ and $a=j$ in the valid part, which becomes $\dimirr{\mu}^{-1}\ket{\mu,b}\otimes\sum_{j}r_{j}^{\mu,j}=\dimirr{\mu}^{-1}\ket{\mu,b}\otimes v_{\mu,i}(M)$. The second keeps the invalid part only for the trivial block, and then only $\iota_{1}$ survives.
\end{proof}

\begin{proof}[Proof of \eqref{eq:A-backward} and of the costs]
The two vectors inside the bracket of \eqref{eq:collapse} lie in the ranges of $\Pval\otimes\Id$ and $\Pinv\otimes\Id$, so they are orthogonal, and $M^{\dagger}$ is unitary. Therefore
\begin{align*}
\Tov{\mu}{i}{\Rbw{M}}
&=\frac{1}{\dimirr{\mu}}\sum_{b=1}^{\dimirr{\mu}}\norm{\Aop{\mu}{i}{\Rbw{M}}\bvec{\mu}{i}{b}}^{2}
&&\why{as in the proof of \eqref{eq:A-forward}}\\
&=\frac{1}{\dimirr{\mu}}\sum_{b=1}^{\dimirr{\mu}}\Bigl(\frac{\norm{v_{\mu,i}(M)}^{2}}{\dimirr{\mu}^{2}}+\delta_{\mu,1}\,\leak{i}{M}\Bigr)
&&\why{Pythagoras and \eqref{eq:leak}}\\
&=\Fid{\mu}{i}{M}^{2}+\delta_{\mu,1}\,\leak{i}{M}
&&\why{by \eqref{eq:F} and $\dimirr{1}=1$}.
\end{align*}
For the costs, the forward circuit prepares $\unif=\QFT^{\dagger}\ket{1,1,1}$, queries and transforms. The controlled backward circuit applies $M$, the gadget for $D(g)$ described after \cref{def:circuits}, and $M^{\dagger}$. On invalid strings the gadget acts as the identity, because $\QFT^{\dagger}$ maps invalid Fourier strings to strings that encode no group element, on which the multiplication circuit acts trivially.
\end{proof}

Since the forward circuit never produces an invalid label, the round trip is an exact representation with $\Tov{\mu}{i}{\Rbw{\Mfw{R}}}=\Tov{\mu}{i}{R}$. By the costs in \cref{thm:A}, the duality also compares circuit complexities at the same accuracy. The smallest extraction with $F^{2}\ge\delta$ on every block costs at most the smallest implementation with $T\ge\delta$ plus two Fourier transforms. Conversely, the backward circuit of an extraction with $F^{2}\ge\delta$ is an exact representation with $T\ge\delta$ that costs twice as much plus two Fourier transforms and one multiplication. The approximate duality of \cite[Theorems~5.8 and~5.10]{BNZ25} changes $\delta$ in each direction.

\begin{corollary}[Aaronson--Atia--Susskind with equality]\label{cor:aas}
Let $G=\Z_{2}$ act on $\mathrm{span}\{\ket{x},\ket{y}\}$ by the swap. For a unitary $U$ put $a=\bra{y}U\ket{x}$ and $b=\bra{x}U\ket{y}$. The forward circuit of the implementation $(\Id,e^{i\theta}U)$, which is the controlled test of $U$ with a phase on the control, distinguishes $\ket{x}+\ket{y}$ from $\ket{x}-\ket{y}$ with advantage exactly $\frac12\Rea(e^{i\theta}(a+b))$. Conversely, for an extraction $M$ with a one-qubit label register and distinguishing advantage $\Delta$, the backward unitary $U=\Rbw{M}(1)$ satisfies $\frac12(a+b)=\Delta$.
\end{corollary}

\begin{proof}
Both blocks are one-dimensional, spanned by $\ket{\psi_{\pm}}=(\ket{x}\pm\ket{y})/\sqrt{2}$ with $S(1)\psi_{\pm}=\pm\psi_{\pm}$. For an implementation $R$ with $R(0)=\Id$ and $R(1)=V$ unitary, the definition of the two-point overlap gives
\begin{align*}
T_{\pm}(R)
&=\Bigl\lVert\tfrac12\bigl(\psi_{\pm}\pm V\psi_{\pm}\bigr)\Bigr\rVert^{2}
&&\why{$S(1)^{\dagger}\psi_{\pm}=\pm\psi_{\pm}$}\\
&=\tfrac12\bigl(1\pm\Rea\bra{\psi_{\pm}}V\ket{\psi_{\pm}}\bigr)
&&\why{$V$ is unitary}.
\end{align*}
The distinguishing advantage of an extraction is $F_{+}^{2}+F_{-}^{2}-1$, and
\begin{align*}
T_{+}(R)+T_{-}(R)-1
&=\tfrac12\Rea\bigl(\bra{\psi_{+}}V\ket{\psi_{+}}-\bra{\psi_{-}}V\ket{\psi_{-}}\bigr)
&&\why{the display above}\\
&=\tfrac12\Rea\bigl(\bra{x}V\ket{y}+\bra{y}V\ket{x}\bigr)
&&\why{expanding $\psi_{\pm}$ in the basis $\ket{x},\ket{y}$}.
\end{align*}
For $V=e^{i\theta}U$, \eqref{eq:A-forward} turns the left side into the advantage of the forward circuit, which is the first claim. For the converse, a one-qubit label register has no invalid strings, so \eqref{eq:A-backward} gives $T_{\pm}(\Rbw{M})=F_{\pm}(M)^{2}$, and the display with $V=U$ gives $\frac12\Rea(a+b)=\Delta$. The unitary $U=M^{\dagger}(Z_{\reg{\Lambda}}\otimes\Id)M$ is Hermitian, so $a=\conj{b}$ and $a+b$ is real.
\end{proof}

Both directions of \cite[Theorem~2]{AAS20} therefore hold with equality.

\subsection{The reverse direction under an amplitude hypothesis}\label{sec:bnz510}

The reverse direction of the approximate duality \cite[Theorem~5.10]{BNZ25} starts from the hypothesis that, for some junk vectors $\ket{\phi_{\lambda,i}}$, the amplitudes
\begin{equation}\label{eq:amp}
a_{\lambda,i}=\frac{1}{\dimirr{\lambda}}\sum_{j=1}^{\dimirr{\lambda}}\bigl(\bra{\lambda,j}\otimes\bra{\phi_{\lambda,i}}\bigr)\,M\,\bvec{\lambda}{i}{j}
\qquad\text{satisfy}\qquad
\sum_{\lambda,i}\frac{\dimirr{\lambda}}{\dim\Vs}\,\Rea a_{\lambda,i}\ \ge\ 1-\varepsilon.
\end{equation}
The backward circuit is then measured by its one-point distance
\begin{equation}\label{eq:dist}
\dist{R}=\frac{1}{\dim\Vs}\,\E_{g\in G}\fnorm{\bigl(R(g)-S(g)\bigr)\Pi_{\Vs}}^{2}=2-2\,\Rea\Qbar{R}.
\end{equation}
The second equality follows by expanding the norm, since $R(g)\Pi_{\Vs}$ and $S(g)\Pi_{\Vs}$ are partial isometries with initial space $\Vs\otimes\ket{0}$.

\begin{theorem}[the reverse direction, exact form]\label{thm:bnz510}
For every extraction $M$,
\begin{equation}\label{eq:bnz510}
\dist{\Rbw{M}}=2\bigl(1-\Ftwo{M}\bigr)-\frac{2}{\dim\Vs}\sum_{i}\leak{i}{M}.
\end{equation}
Under the hypothesis \eqref{eq:amp} with $\varepsilon\le1$, $\dist{\Rbw{M}}\le2\varepsilon(2-\varepsilon)$, and this bound is attained.
\end{theorem}

\begin{proof}
The backward circuit is a representation, so $\Qbar{\Rbw{M}}=\Tbar{\Rbw{M}}$ by \cref{lem:onetwo}. Averaging \eqref{eq:A-backward} with the Plancherel weights and inserting it into \eqref{eq:dist} gives \eqref{eq:bnz510}. For the bound, the Cauchy--Schwarz inequality gives $\abs{a_{\lambda,i}}=\abs{\braket{\phi_{\lambda,i}|v_{\lambda,i}(M)}}/\dimirr{\lambda}\le\Fid{\lambda}{i}{M}$. Hence
\begin{align*}
\Ftwo{M}
&\ge\sum_{\lambda,i}\frac{\dimirr{\lambda}}{\dim\Vs}\bigl(\Rea a_{\lambda,i}\bigr)^{2}
&&\why{Cauchy--Schwarz, as above}\\
&\ge\Bigl(\sum_{\lambda,i}\frac{\dimirr{\lambda}}{\dim\Vs}\Rea a_{\lambda,i}\Bigr)^{2}
&&\why{Jensen's inequality}\\
&\ge(1-\varepsilon)^{2}
&&\why{hypothesis \eqref{eq:amp}}.
\end{align*}
Inserting this into \eqref{eq:bnz510} and dropping the leaks gives $\dist{\Rbw{M}}\le2-2(1-\varepsilon)^{2}=2\varepsilon(2-\varepsilon)$.

For attainment, let $G=\Z_{2}$ act by the swap on $\mathrm{span}\{\ket{x},\ket{y}\}$, and let $M$ apply a Hadamard gate to a fresh label qubit and nothing else, so that $M\psi=\ket{+}\otimes\psi$. With the junk vectors $\ket{\psi_{\pm}}$, both amplitudes \eqref{eq:amp} equal $1/\sqrt{2}$, so $1-\varepsilon=1/\sqrt{2}$ and $2\varepsilon(2-\varepsilon)=1$. The backward circuit is $\Rbw{M}(1)=X_{\reg{\Lambda}}\otimes\Id$, which maps $\Vs\otimes\ket{0}$ to the orthogonal space $\Vs\otimes\ket{1}$. Hence $\fnorm{(\Rbw{M}(1)-S(1))\Pi_{\Vs}}^{2}=4$, and \eqref{eq:dist} gives $\dist{\Rbw{M}}=\frac12\cdot\frac12(0+4)=1$.
\end{proof}

\section{Optimality and the Intrinsic Square}\label{sec:optimality}

\subsection{Minimax optimality of the forward circuit}\label{sec:B}

Optimality of an extraction cannot be judged instance by instance, since an extraction that knows the target decodes it without any query. Optimality must therefore be uniform over implementations that are equally good in the sense of \cref{mthm:A}, for an algorithm that does not know where the target sits. Throughout this section $\Wsp=\Hs\otimes\As$ is the working space, of dimension $N$, and the target may sit anywhere in it.

\begin{definition}[one-query algorithms and the minimax value]\label{def:alg}
A \emph{one-query algorithm} $\Alg=(\reg{E},V_{1},V_{2})$ consists of a memory register $\reg{E}$ and two isometries
\begin{equation*}
V_{1}\colon\Wsp\to\C[G]\otimes\Wsp\otimes\reg{E},
\qquad
V_{2}\colon\C[G]\otimes\Wsp\otimes\reg{E}\to\reg{\Lambda}\otimes\reg{K}\otimes\reg{J}.
\end{equation*}
On an implementation $R$ it realises the extraction $\Alg_{R}=V_{2}(\CR\otimes\Id_{\reg{E}})V_{1}$. An \emph{instance} is a pair $(R,U)$ of an implementation and a unitary on $\Wsp$, with target $S_{U}=USU^{\dagger}$ and adapted basis $U\bvec{\mu}{i}{j}$. For a block $(\mu,i)$ and $\delta\in[0,1]$, the \emph{minimax value} is
\begin{equation}\label{eq:minimax}
\mmv{\mu}{i}{\delta}=\sup_{\Alg}\ \inf\Bigl\{\Fid{\mu}{i}{\Alg_{R};S_{U}}^{2}\ \colon\ (R,U)\text{ an instance with }\Tov{\mu}{i}{R;S_{U}}\ge\delta\Bigr\},
\end{equation}
where $T(R;S_{U})$ and $F(\,\cdot\,;S_{U})$ are computed for the target $S_{U}$.
\end{definition}

Intermediate measurements, randomness and mixed ancillas are covered by Stinespring dilation. The algorithm knows $G$, the abstract target and the block, but neither $U$ nor $R$.

\begin{theorem}[one-query optimality]\label{thm:B}
For every finite group, every target, every block $(\mu,i)$ and every $\delta\in[0,1]$,
\begin{equation}\label{eq:B}
\mmv{\mu}{i}{\delta}=\max\Bigl(\delta,\ \frac{1}{\dimirr{\mu}^{2}}\Bigr).
\end{equation}
The forward circuit attains $\delta$ on every instance and on every block simultaneously. The algorithm that places its input in the junk and outputs $\ket{\mu}\ket{1}$ attains $1/\dimirr{\mu}^{2}$.
\end{theorem}

The lower bound is \eqref{eq:A-forward} for the target $S_{U}$, together with a direct computation for the guess, whose Uhlmann vector is $\ket{e}\otimes R(e)U\bvec{\mu}{i}{1}$ and has norm one. For $\dimirr{\mu}=1$ the value is $1$ and there is nothing more to prove. For $d=\dimirr{\mu}\ge2$ and $\delta'=\max(\delta,1/d^{2})$, the upper bound uses the instances
\begin{equation}\label{eq:B-instances}
R=UU_{0}\,S\,X_{V}\,U^{\dagger},
\end{equation}
where $U$ is a Haar-random embedding, $U_{0}$ a Haar-random left gauge, and $X_{V}$ a scrambler that acts on the block by $VxV^{\dagger}$ with $V$ Haar and $\abs{\tr x}^{2}=d^{2}\delta'$. Averaging over $U_{0}$ makes the output of every algorithm an affine function of a single moment of the instances. Averaging over $V$ then depolarises this moment with a weight fixed by $\delta'$, and on the depolarised part no algorithm exceeds $1/d^{2}$. The same argument proves the intrinsic square below, and we give the proof of both upper bounds in \cref{sec:onepoint}.

\subsection{Low agreement}\label{sec:lowagreement}\label{sec:qstar}

Cryptographic reductions start from an adversary that is only slightly better than trivial, and the natural promise is then a one-point overlap of size $\delta$. We determine what a single query achieves under this promise. We fix a block $(\mu,i)$, write $d=\dimirr{\mu}$ and $\Pi=\Pib{\mu}{i}$, and work with the full working space $\Wsp$ of dimension $N$. In this section the target is extended to the working space as $S(g)\otimes\Id_{\As}$ rather than by the identity. This changes none of the overlaps, since they involve $S$ only through products with block projectors.

The one-point overlap depends on the left gauge (\cref{lem:onetwo}). Its best value over all gauges is
\begin{equation}\label{eq:qstar}
\Qst{\mu}{i}{R}=\max_{Y\in\Unitary(\Wsp)}\abs{\Qov{\mu}{i}{YR}}.
\end{equation}

\begin{lemma}[the sandwich]\label{lem:sandwich}
For every implementation $R$, the gauge-optimised overlap is the normalised trace norm of the twirl average, and it controls the two-point overlap from both sides,
\begin{equation}\label{eq:sandwich}
\Qst{\mu}{i}{R}=\frac{1}{d}\norm{\Aop{\mu}{i}{R}}_{1},
\qquad
\Qst{\mu}{i}{R}^{2}\ \le\ \Tov{\mu}{i}{R}\ \le\ \Qst{\mu}{i}{R}.
\end{equation}
\end{lemma}

\begin{proof}
Write $A=\Aop{\mu}{i}{R}$. Since $\Aop{\mu}{i}{YR}=YA$ and $A=A\Pi$, we have $\Qov{\mu}{i}{YR}=d^{-1}\tr(\Pi YA)=d^{-1}\tr(YA)$. The maximum of $\abs{\tr(YA)}$ over unitaries $Y$ is the trace norm of $A$, attained by the polar decomposition. This proves the first identity. For the inequalities, let $\sigma_{1},\dots,\sigma_{d}$ be the singular values of $A$, which are at most $1$ because $A$ is an average of contractions. Then
\begin{align*}
\Qst{\mu}{i}{R}^{2}=\Bigl(\frac{1}{d}\sum_{k=1}^{d}\sigma_{k}\Bigr)^{2}
&\le\frac{1}{d}\sum_{k=1}^{d}\sigma_{k}^{2}=\Tov{\mu}{i}{R}
&&\why{Cauchy--Schwarz}\\
&\le\frac{1}{d}\sum_{k=1}^{d}\sigma_{k}=\Qst{\mu}{i}{R}
&&\why{$\sigma_{k}^{2}\le\sigma_{k}$}.
\qedhere
\end{align*}
\end{proof}

A promise $\Rea Q\ge\delta$ therefore gives $T\ge\delta^{2}$, and by \cref{thm:A} a one-query extraction with squared fidelity $\delta^{2}$. The question is whether the square is necessary.

\subsection{Moments and twirls}\label{sec:moments}

A \emph{law} $\Law$ is a distribution on implementations. Its \emph{gauged hidden ensemble} is the distribution of the instances $(UU_{0}R_{0}U^{\dagger},U)$, with $U$ and $U_{0}$ Haar on $\Unitary(\Wsp)$ and $R_{0}\sim\Law$, all independent. Algorithms may query $\CR$ and $\CR^{\dagger}$. They may also receive copies of the maximally mixed state on the hidden target $U(\Vs\otimes\ket{0})$, and apply the reflection about it controlled on any register. The input is half of the maximally entangled state $\ket{\Omega}$ of \cref{lem:uhlmann}, embedded by $U$, and the score is the squared fidelity with respect to $S_{U}$.

\begin{lemma}[moment principle]\label{lem:moments}
For a law $\Law$, the \emph{Gram moment} is $\Gram{\Law}(g,h)=\E\bigl[R_{0}(h)^{\dagger}R_{0}(g)\bigr]$ with $R_{0}\sim\Law$. Fix $U$ and put $R=UU_{0}R_{0}U^{\dagger}$. Then
\begin{align}
\E_{U_{0},R_{0}}\,\CR\bigl(\ket{g}\bra{h}\otimes Y\bigr)\CR^{\dagger}
&=\ket{g}\bra{h}\otimes\tr\bigl(U\Gram{\Law}(g,h)U^{\dagger}\,Y\bigr)\,\frac{\Id}{N},\label{eq:moments}\\
\E_{U_{0},R_{0}}\,\CR^{\dagger}\bigl(\ket{g}\bra{h}\otimes Y\bigr)\CR
&=\ket{g}\bra{h}\otimes\frac{\tr(Y)}{N}\,U\Gram{\Law}(h,g)U^{\dagger}.\label{eq:moments-inv}
\end{align}
Consequently, the average output of every one-query algorithm depends on $\Law$ only through $\Gram{\Law}$, and it is affine in $\Gram{\Law}$.
\end{lemma}

\begin{proof}
Put $W'=UU_{0}$, which is Haar distributed and independent of $R_{0}$, so that $R(g)=W'R_{0}(g)U^{\dagger}$. The Haar average of $W'XW'^{\dagger}$ is $\tr(X)\,\Id/N$. Therefore
\begin{align*}
\E_{U_{0}}\,R(g)\,Y\,R(h)^{\dagger}
&=\frac{\Id}{N}\,\tr\bigl(R_{0}(g)U^{\dagger}YU\,R_{0}(h)^{\dagger}\bigr)
&&\why{Haar average over $W'$}\\
&=\frac{\Id}{N}\,\tr\bigl(R_{0}(h)^{\dagger}R_{0}(g)\,U^{\dagger}YU\bigr)
&&\why{cyclicity},
\end{align*}
and averaging over $R_{0}$ gives \eqref{eq:moments}. The identity \eqref{eq:moments-inv} follows in the same way from the Haar average of $W'^{\dagger}XW'$. A one-query algorithm applies a channel that does not depend on $(U_{0},R_{0})$, then the query, and then another such channel. The test states and the reflection depend on $U$ only. Its average output is therefore a linear function of the averaged query channel, which is affine in $\Gram{\Law}$.
\end{proof}

\subsection{One query loses exactly a square}\label{sec:onepoint}

\begin{theorem}[the square is intrinsic for one query]\label{thm:onepoint}
Let $d\ge2$ and $\delta\in[0,1]$. Consider one-query algorithms with a forward or an inverse query, test states and the target reflection, and instances with $\Qst{\mu}{i}{R;S_{U}}\ge\delta$. The minimax value of the squared fidelity is $\max(\delta^{2},1/d^{2})$. The forward circuit attains $\delta^{2}$, and the guess of \cref{thm:B} attains $1/d^{2}$.
\end{theorem}

\begin{proof}
The lower bounds are \cref{lem:sandwich} combined with \eqref{eq:A-forward}, and the guess of \cref{thm:B}. For the upper bound, put $\delta'=\max(\delta^{2},1/d^{2})$ and choose a unitary $x$ on the block with $\abs{\tr x}^{2}=d^{2}\delta'$. Let $R_{0}=SX_{V}$, where $X_{V}$ acts on the block as $VxV^{\dagger}$ with $V$ Haar, and as the identity elsewhere. By Schur's lemma $\Aop{\mu}{i}{R_{0}}=(\tr x/d)\,\Pi$, so
\begin{equation*}
\Qst{\mu}{i}{R_{0}}=\frac{\abs{\tr x}}{d}=\sqrt{\delta'}\ \ge\ \delta
\end{equation*}
on every instance of the gauged hidden ensemble. The Haar twirl of a unitary channel with $\abs{\tr x}^{2}=d^{2}\delta'$ is the depolarising channel $q\,\mathrm{id}+(1-q)\tr(\cdot)\Id/d$ with weight
\begin{equation}\label{eq:q-weight}
q=\frac{d^{2}\delta'-1}{d^{2}-1}\ \ge\ 0,
\end{equation}
by \cref{lem:twirl}. Applied to the Gram moment $\E_{V}X_{V}^{\dagger}S(h^{-1}g)X_{V}$, it gives
\begin{equation*}
\Gram{\Law}=q\,\Gram{S}+(1-q)\,\Gram{\mathrm{dep}},
\qquad
\Gram{S}(g,h)=S(h^{-1}g),
\end{equation*}
where $\Gram{\mathrm{dep}}$ is the Gram moment of $SX$ with $X$ Haar on the block. By \cref{lem:moments}, the averaged channel of an algorithm on the law with moment $\Gram{\mathrm{dep}}$ depends on $U$ only through $U\Gram{\mathrm{dep}}U^{\dagger}$ and the test resources. Both are unchanged under $U\mapsto UV_{v}$ for every unitary $v$ on the block, because $\Gram{\mathrm{dep}}$ commutes with $V_{v}=v\oplus\Id$ and $V_{v}$ preserves the target. Haar invariance lets us average over $v$. Averaged over a Haar unitary $v$ on the block, the input $(\Id\otimes UV_{v})\ket{\Omega}$ becomes the product state $(\Id/d)\otimes U(\Pi/d)U^{\dagger}$, on which every channel is blind in the sense of \cref{lem:blind}, so the score on this law is at most $1/d^{2}$. The score on the law with moment $\Gram{S}$ is at most $1$. By the affine dependence of \cref{lem:moments}, every algorithm scores at most
\begin{equation*}
q\cdot1+(1-q)\cdot\frac{1}{d^{2}}=\delta'
\end{equation*}
on the law of $R_{0}$.
\end{proof}

\begin{proof}[Proof of the upper bound in \cref{thm:B}]
Let $d\ge2$ and $\delta'=\max(\delta,1/d^{2})$, and run the proof of \cref{thm:onepoint} with this value of $\delta'$. Its instances are those of \eqref{eq:B-instances}. Each of them satisfies
\begin{align*}
\Tov{\mu}{i}{UU_{0}SX_{V}U^{\dagger};S_{U}}
&=\Tov{\mu}{i}{SX_{V};S}
&&\why{\cref{lem:onetwo}, and covariance under $U$}\\
&=\frac{1}{d}\,\fnorm{\frac{\tr x}{d}\,\Pi}^{2}=\delta'\ \ge\ \delta
&&\why{Schur's lemma, as above}.
\end{align*}
A one-query algorithm in the sense of \cref{def:alg} is one of the algorithms allowed in \cref{thm:onepoint}, so its average score over these instances is at most $q+(1-q)/d^{2}=\delta'$. An infimum is at most an average.
\end{proof}

The minimax values $\max(\delta,1/d^{2})$ and $\max(\delta^{2},1/d^{2})$ differ exactly by the gap $Q^{\star2}\le T$ of \cref{lem:sandwich}, and the same circuit attains both. The proof also shows that \cref{thm:B} survives inverse queries, test states and reflections. The square in one-point bounds is therefore a property of the promise, not of the circuit.

\section[Application to Quantum Lightning]{Application to Quantum Lightning from Group Actions}\label{sec:lightning}

\subsection{Preactions and the two assumptions}\label{sec:preaction}

In quantum lightning \cite{Zha19}, anyone can mint a banknote, but nobody, the minter included, can produce two copies of the same banknote. Bostanci, Nehoran and Zhandry build such a scheme from a cryptographic group action \cite{ADMP20}. Let $G$ act semiregularly and transitively on a set $X$ with base point $x$, so that $g\mapsto g*x$ is a bijection, and write $\ket{g}$ for $\ket{g*x}$. This identification is used only in the analysis, since computing $g$ from $g*x$ is the discrete logarithm of the action. The \emph{action} and the \emph{preaction} of $h$ are the left and right regular representations on $\C[X]$,
\begin{equation}\label{eq:actions}
\Lreg(h)\ket{g}=\ket{hg},
\qquad
\Rreg(h)\ket{g}=\ket{gh^{-1}}.
\end{equation}
The action is efficient by assumption, and the preaction is the map whose hardness Bostanci, Nehoran and Zhandry assume \cite[Section~6.3]{BNZ25}. By \eqref{eq:translations}, the preaction acts on the first Fourier index and the action on the second. We take $\Rreg$ as the target, on $\Vs=\C[X]$, with blocks $\W{\lambda}{b}$ spanned by $\bvec{\lambda}{b}{a}=\QFT^{\dagger}\ket{\lambda,a,b}$ for $1\le a\le\dimirr{\lambda}$. The second Fourier index $b$ labels the copy. The first index $a$, which we call the \emph{right index}, is what an extraction of $\Rreg$ outputs. The banknotes of \cite{BNZ25} are the complex conjugates of this adapted basis, which amounts to the relabelling $\lambda\leftrightarrow\conj{\lambda}$ and changes no Plancherel average.

The challenger of \cite{BNZ25} samples $h_{1},h_{2}$ uniformly and applies $\Lreg(h_{1})\Rreg(h_{2})^{\beta}$ to the register it receives. Averaged over $h_{1}$ and $h_{2}$, it acts as one of two channels $\Chal{0}$ and $\Chal{1}$. Schur orthogonality gives
\begin{equation}\label{eq:challenger}
\Chal{0}\bigl(\ket{\psi_{\lambda,b,a}}\bra{\psi_{\lambda',b',a'}}\bigr)=\frac{\delta_{\lambda\lambda'}\,\delta_{bb'}}{\dimirr{\lambda}}\sum_{k=1}^{\dimirr{\lambda}}\ket{\psi_{\lambda,k,a}}\bra{\psi_{\lambda,k,a'}},
\qquad
\Chal{1}=\TA\circ\Chal{0},
\end{equation}
where $\TA(\sigma)=\E_{h}\Rreg(h)\sigma\Rreg(h)^{\dagger}$ completely depolarises the right index within each label, and reference systems are left untouched. The action branch thus depolarises the copy index and keeps every coherence in the right index, while the preaction branch depolarises both.

\emph{Preaction hardness} \cite[Assumption~1]{BNZ25} states, in our words, that every efficient algorithm which receives $g*x$ and $h$ for uniform $g$ and $h$ outputs $gh^{-1}*x$ with probability at most $1/\abs{G}+\varepsilon$. \emph{Preaction indistinguishability} \cite[Assumption~2]{BNZ25} states that every efficient algorithm which sends one register to the challenger and receives it back has acceptance probabilities that differ by at most $\varepsilon$ between $\beta=0$ and $\beta=1$. Bostanci, Nehoran and Zhandry relate the two assumptions through the duality \cite[Theorem~6.10]{BNZ25}. Their argument passes from an adversary to an implementation, from the implementation to an extraction through the duality, and from the extraction to a distinguisher. We give an exact version of each step.

\subsection{Adversaries and implementations}\label{sec:adversaries}

A \emph{preaction adversary} is a family of unitaries $B_{h}$ on $\C[X]\otimes\reg{W}$, with a workspace $\reg{W}$ that starts in $\ket{0}$, together with an output register with basis $X$. Its success probability is
\begin{equation}\label{eq:success}
p(B)=\E_{y,h}\norm{\bigl(\bra{yh^{-1}}\otimes\Id\bigr)\,B_{h}\ket{y}\ket{0}}^{2},
\end{equation}
where the projection acts on the output register. The adversary is \emph{in place} if the output register is $\C[X]$. Then $R(h)=B_{h}$ is an implementation of $\Rreg$, and its Plancherel averages are
\begin{equation}\label{eq:lightning-averages}
\Tbar{R}=\frac{1}{\abs{G}}\fnorm{\E_{h\in G}R(h)\Rreg(h)^{\dagger}\Pi_{\Vs}}^{2},
\qquad
\Qbar{R}=\E_{g,h\in G}\bra{gh^{-1},0}R(h)\ket{g,0}.
\end{equation}
The second identity is the trace in \eqref{eq:TQ}, evaluated in the basis $\ket{g,0}$ and averaged with the Plancherel weights. The quantity $\Qbar{R}$ is the normalised Hilbert--Schmidt inner product $\langle U,\widetilde{U}\rangle$ of the ideal and the actual controlled preaction that appears in the proof of \cite[Lemma~6.11]{BNZ25}.

\begin{proposition}[three figures of merit]\label{prop:611}
Every in-place adversary satisfies $\abs{\Qbar{R}}^{2}\le p(B)$ and $\abs{\Qbar{R}}^{2}\le\Tbar{R}$. The implementations of \cref{tab:611} show that no other inequality between $p$, $\Rea\Qbar{R}$ and $\Tbar{R}$ holds in general.
\end{proposition}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\rowcolors{2}{Celadon}{white}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{6.0cm}ccc@{}}
\toprule
 & In-place implementation $R(h)$ & $p$ & $\Rea\Qbar{R}$ & $\Tbar{R}$\\
\midrule
(a) & $\chi(h)\Rreg(h)$, with $\chi$ a non-trivial linear character & $1$ & $0$ & $0$\\
(b) & $\Rreg(k)\Rreg(h)$, with $k\ne e$ & $0$ & $0$ & $1$\\
(c) & $\ket{y,0}\mapsto\alpha\ket{yh^{-1},0}+\sqrt{1-\alpha^{2}}\ket{y,1}$ & $\alpha^{2}+\frac{1-\alpha^{2}}{\abs{G}}$ & $\alpha$ & $\alpha^{2}+\frac{1-\alpha^{2}}{\abs{G}}$\\
(d) & $\ket{y,0}\mapsto\ket{y}\ket{yh^{-1}}_{\reg{W}}$, the answer written into the workspace & $\frac{1}{\abs{G}}$ & $0$ & $\frac{1}{\abs{G}}$\\
\bottomrule
\end{tabular}
\caption{Four in-place implementations of the preaction, with $0<\alpha<1$, and their three figures of merit. In (d) the workspace is spanned by $\ket{0}$ and a copy of $X$.}
\label{tab:611}
\end{table}

\begin{proof}
For the first inequality, we drop the workspace components other than $\ket{0}$ in \eqref{eq:success},
\begin{align*}
p(B)
&\ge\E_{g,h\in G}\abs{\bra{gh^{-1},0}R(h)\ket{g,0}}^{2}
&&\why{projection onto $\ket{0}_{\reg{W}}$}\\
&\ge\abs{\Qbar{R}}^{2}
&&\why{Jensen's inequality and \eqref{eq:lightning-averages}}.
\end{align*}
The second inequality is \cref{lem:onetwo} block by block, followed by Jensen's inequality for the Plancherel weights.

We verify the table. In (a) the output is always correct, and $\E_{h}\chi(h)\Rreg(h)\Rreg(h)^{\dagger}=0$ makes both overlaps vanish. In (b) the left gauge $\Rreg(k)$ gives $\Tbar{R}=1$ by \cref{lem:onetwo}, while the output $gh^{-1}k^{-1}$ is never correct. In (c) every matrix element in \eqref{eq:lightning-averages} equals $\alpha$. The output is correct on the first branch, and on the second branch only for $h=e$. The same two contributions give $\norm{\E_{h}R(h)\ket{gh,0}}^{2}=\alpha^{2}+(1-\alpha^{2})/\abs{G}$, which is $\Tbar{R}$. In (d) the register $\C[X]$ keeps $y$ and the workspace never returns to $\ket{0}$, so the output is correct only for $h=e$ and $\norm{\E_{h}R(h)\ket{gh,0}}^{2}=1/\abs{G}$.
\end{proof}

Examples (a) and (c) show that the success probability and $\langle U,\widetilde{U}\rangle$ can differ in either direction, so the three figures of merit have to be kept apart. Example (d) is how most algorithms compute. Both defects disappear if one computes out of place and uncomputes after copying the result, and then erases the input with a second, inverse preaction.

\begin{proposition}[in-place conversion]\label{prop:convert}
Let $B$ be an adversary with success probability $p$. Let $U_{h}=B_{h}^{\dagger}\,\mathrm{ADD}\,B_{h}$, which adds the output into a fresh register $\reg{O}$. Let $U'_{h^{-1}}$ be the same construction for $B_{h^{-1}}$, with input $\reg{O}$ and with its output subtracted from $\C[X]$, and put $C(h)=\mathrm{SWAP}_{\C[X],\reg{O}}\,U'_{h^{-1}}\,U_{h}$. This in-place implementation makes four calls to the adversary or its inverse and satisfies $\Rea\Qbar{C}\ge2p^{2}-1$. If $p=1$, then $C(h)$ acts as $\Rreg(h)$ on $\Vs$.
\end{proposition}

The proof is in \cref{app:convert}.

\subsection{Exact distinguishing advantages}\label{sec:advantages}

A one-query distinguisher prepares a register, sends it to the challenger and tests what comes back. The distinguisher of \cite[Lemma~6.15]{BNZ25} mints a banknote with known indices, sends it, applies $\Mfw{R}$ to the returned register and checks the label and the index. The \emph{coherent distinguisher} prepares the minting state $\abs{G}^{-1/2}\sum_{g}\ket{g^{-1}}_{\reg{Ref}}\ket{g*x}$ without measuring it and sends the second register. It then applies $\QFT$ to $\reg{Ref}$ and $\Mfw{R}$ to the returned register. It accepts if the two labels agree, say with value $\lambda$, and the second reference index together with the extracted index is found in the state $\ket{\Phi_{\lambda}}=\dimirr{\lambda}^{-1/2}\sum_{c}\ket{c}\ket{c}$. By Schur orthogonality the minting state is
\begin{equation}\label{eq:mint}
(\QFT\otimes\Id)\,\frac{1}{\sqrt{\abs{G}}}\sum_{g\in G}\ket{g^{-1}}\ket{g}=\sum_{\lambda\in\Ghat}\sqrt{\Pl{G}(\lambda)}\ \frac{1}{\sqrt{\dimirr{\lambda}}}\sum_{a=1}^{\dimirr{\lambda}}\ket{\lambda,a}_{\reg{Ref}}\otimes\ket{\Omega_{\lambda,a}},
\end{equation}
where $\ket{\Omega_{\lambda,a}}=\dimirr{\lambda}^{-1/2}\sum_{c}\ket{c}_{\reg{Ref}}\bvec{\lambda}{a}{c}$ is the maximally entangled state of the block $(\lambda,a)$ from \cref{lem:uhlmann}.

Two more quantities enter the advantages. The \emph{label leak} of the forward circuit on the label $\lambda$ is
\begin{equation}\label{eq:label-leak}
\ell_{\lambda}(R)=\frac{1}{\dimirr{\lambda}^{2}}\tr\Bigl(\Piiso{\lambda}\,\Mfw{R}^{\dagger}\bigl(\Id-\ket{\lambda}\bra{\lambda}_{\reg{\Lambda}}\bigr)\Mfw{R}\,\Piiso{\lambda}\Bigr)\ \in\ [0,1],
\end{equation}
the weight that the forward circuit sends from the isotypic component of $\lambda$ to other labels.

\begin{theorem}[exact distinguishing advantages]\label{thm:advantages}
For every in-place implementation $R$ of the preaction, the coherent distinguisher has advantage
\begin{equation}\label{eq:adv-coh}
\Adv{coh}{R}=\Tbar{R}-\frac{1}{\abs{G}}\sum_{\lambda}\bigl(1-\ell_{\lambda}(R)\bigr)\ \ge\ \Tbar{R}-\cp{G},
\end{equation}
where $\cp{G}=k(G)/\abs{G}=\E_{\Pl{G}}[1/\dimirr{\lambda}^{2}]$ is the commuting probability and $k(G)$ is the number of conjugacy classes. For $R=\Rreg$ the inequality is an equality, and $1-\cp{G}$ is the largest advantage that any test can achieve with the minting input. The distinguisher makes one query to the challenger and one call to $\CR$, and it uses four Fourier transforms and one evaluation of the action.
\end{theorem}

\begin{proof}
By \eqref{eq:mint} and \eqref{eq:challenger}, the action branch only mixes the blocks $(\lambda,a)$ with a fixed $\lambda$, and the first reference index records $a$. The test projects onto $\ket{\Phi_{\lambda}}$ and ignores the junk, so by \cref{lem:uhlmann} it accepts on the block $(\lambda,a)$ with probability $\Fid{\lambda}{a}{\Mfw{R}}^{2}$. Averaging over the blocks,
\begin{align*}
\Pr[\text{accept}\mid\beta=0]
&=\sum_{\lambda}\Pl{G}(\lambda)\,\frac{1}{\dimirr{\lambda}}\sum_{a}\Fid{\lambda}{a}{\Mfw{R}}^{2}
&&\why{by \eqref{eq:mint}}\\
&=\Ftwo{\Mfw{R}}=\Tbar{R}
&&\why{by \eqref{eq:A-forward}}.
\end{align*}
For $\beta=1$ both indices are depolarised. Within the label $\lambda$, the second reference index and the register are then in the state $\Id/\dimirr{\lambda}\otimes\Piiso{\lambda}/\dimirr{\lambda}^{2}$. For every operator $Y$ on the index register, $\bra{\Phi_{\lambda}}(\Id/\dimirr{\lambda}\otimes Y)\ket{\Phi_{\lambda}}=\tr(Y)/\dimirr{\lambda}^{2}$. Writing $P_{\lambda}$ for the projector onto the label $\lambda$, we obtain
\begin{align*}
\Pr[\text{accept}\mid\beta=1]
&=\sum_{\lambda}\Pl{G}(\lambda)\,\frac{1}{\dimirr{\lambda}^{2}}\cdot\frac{1}{\dimirr{\lambda}^{2}}\tr\bigl(P_{\lambda}\Mfw{R}\Piiso{\lambda}\Mfw{R}^{\dagger}\bigr)
&&\why{the identity above}\\
&=\frac{1}{\abs{G}}\sum_{\lambda}\bigl(1-\ell_{\lambda}(R)\bigr)
&&\why{by \eqref{eq:label-leak} and $\Pl{G}(\lambda)=\dimirr{\lambda}^{2}/\abs{G}$}.
\end{align*}
This gives the identity in \eqref{eq:adv-coh}. Finally, the baseline is at most $k(G)/\abs{G}$ because $\sum_{\lambda}1=k(G)$, and the orbit-stabiliser count $\abs{\{(g,h):gh=hg\}}=k(G)\abs{G}$ identifies $k(G)/\abs{G}$ with the commuting probability.

It remains to discuss $R=\Rreg$. The forward circuit is then ideal and never changes the label, so $\ell_{\lambda}=0$ and $\Tbar{\Rreg}=1$. For the coherent input the two challenger outputs are
\begin{equation*}
\bigoplus_{\lambda}\Pl{G}(\lambda)\,\ket{\Phi_{\lambda}}\bra{\Phi_{\lambda}}\otimes\tau_{\lambda}
\qquad\text{and}\qquad
\bigoplus_{\lambda}\Pl{G}(\lambda)\,\frac{\Id}{\dimirr{\lambda}^{2}}\otimes\tau_{\lambda},
\end{equation*}
for states $\tau_{\lambda}$ of the remaining registers. Their trace distance is $\sum_{\lambda}\Pl{G}(\lambda)(1-1/\dimirr{\lambda}^{2})=1-\cp{G}$, which is the largest achievable advantage by the Helstrom bound \cite{Hel69}.
\end{proof}

A test that mints a banknote with known indices accepts on the depolarised branch with probability $\E_{\Pl{G}}[1/\dimirr{\lambda}]$, since a banknote whose right index has been randomised still shows the minted index with probability $1/\dimirr{\lambda}$. Keeping the minting reference lowers this baseline to $\cp{G}$, by \cref{thm:advantages}. The value $\cp{G}$ is also attained by the efficient adversary $R(h)=\Lreg(h^{-1})$, which is correct exactly when $g$ and $h$ commute. This suggests measuring preaction hardness against the baseline $\cp{G}$ rather than $1/\abs{G}$.

\subsection{From indistinguishability to hardness}\label{sec:610}

Let $s_{\mathrm{QFT}}$, $s_{\mathrm{mult}}$ and $s_{\mathrm{act}}$ be the sizes of circuits for the Fourier transform, for the group multiplication and for the map $g\mapsto g*x$, on $n_{G}$ qubits. We say that a controlled in-place implementation of size $s$ is \emph{admissible} if $s+4s_{\mathrm{QFT}}+s_{\mathrm{act}}+O(s_{\mathrm{mult}})+\poly(n_{G})\le s'$, and that a controlled adversary of size $s$ is admissible if the same holds with $4s+O(\log\abs{X})$ in place of $s$.

\begin{theorem}[decision to search]\label{thm:610}
Suppose that every distinguisher of size $s'$ has advantage at most $\delta$ in the preaction indistinguishability game. Then every admissible in-place implementation $R$ satisfies
\begin{equation}\label{eq:610-TQ}
\Tbar{R}\le\delta+\cp{G}
\qquad\text{and}\qquad
\abs{\Qbar{R}}^{2}\le\delta+\cp{G},
\end{equation}
and every admissible preaction adversary has success probability
\begin{equation}\label{eq:610-p}
p\ \le\ \Bigl(\frac{1+\sqrt{\delta+\cp{G}}}{2}\Bigr)^{1/2}.
\end{equation}
\end{theorem}

\begin{proof}
The coherent distinguisher of an admissible $R$ has size at most $s'$, so \cref{thm:advantages} gives $\delta\ge\Adv{coh}{R}\ge\Tbar{R}-\cp{G}$. The bound on $\abs{\Qbar{R}}^{2}$ follows from \cref{prop:611}. For an adversary we apply the second bound of \eqref{eq:610-TQ} to the conversion $C$ of \cref{prop:convert}. Its controlled version makes four calls to the controlled adversary and computes $h^{-1}$ in the control register, so it is admissible, and
\begin{equation*}
2p^{2}-1\ \le\ \Rea\Qbar{C}\ \le\ \sqrt{\delta+\cp{G}}.
\qedhere
\end{equation*}
\end{proof}

The bound on $\abs{\Qbar{R}}^{2}$ is a version of the conclusion of \cite[Theorem~6.10]{BNZ25} for in-place implementations, with constant one and with the baseline $\cp{G}$, which is at most $\E_{\Pl{G}}[1/\dimirr{\lambda}]$. For the success probability of an adversary, the chain gives \eqref{eq:610-p}. This rules out adversaries that succeed noticeably above $1/\sqrt{2}$ and says nothing between $1/\abs{G}$ and $1/\sqrt{2}$, a gap that examples (a) and (b) of \cref{tab:611} show cannot be closed by comparing figures of merit.

\subsection{The optimal loss of one call}\label{sec:onecall}

Is the baseline $\cp{G}$ a weakness of the coherent test, or a limit of every reduction? On a linear character the two branches of the challenger coincide, so labels of dimension one carry no signal and only dilute the advantage. Discarding them sharpens the reduction, and we show that nothing else helps. An answer of this kind needs a model in which a reduction cannot compute the preaction by itself. In Fourier coordinates $\C[X]\cong\bigoplus_{\lambda}\reg{A}_{\lambda}\otimes\reg{B}_{\lambda}$, where the preaction acts on the right index $\reg{A}_{\lambda}$ and the action on $\reg{B}_{\lambda}$. The operators that commute with every $\Rreg(h)$ form the algebra spanned by the action, which acts trivially on the right index.

\begin{definition}[hidden-index reductions]\label{def:hidden-index}
A \emph{$q$-call reduction} acts on work registers and on $X$-registers, each with a workspace. It may prepare $X$-registers in $\ket{x}$ and apply \emph{public} operations, which commute with $\Rreg(h)$ on every $X$-register. The action, the minting state, Fourier transforms of group registers and label measurements are public. It may also make $q$ calls to $\CR$ or $\CR^{\dagger}$, send one $X$-register to the challenger once, and output a bit. The \emph{$q$-call value} $\Vq{q}{t}$ is the largest advantage that such a reduction can guarantee for every in-place implementation with $\Tbar{R}\ge t$.
\end{definition}

The model contains every reduction of this section. It excludes comparisons, copies and coherent permutations of $X$-registers, which commute only with the diagonal preaction on all registers at once. For $t\in[0,1]$, put $\cG{G}{t}=0$ if $t\le\cp{G}$. Otherwise let $\cG{G}{t}$ be the unique $c\in(0,1-1/d_{\max}^{2}]$ with
\begin{equation}\label{eq:cG}
\sum_{\lambda\in\Ghat}\Pl{G}(\lambda)\,\min\Bigl(1,\ c+\frac{1}{\dimirr{\lambda}^{2}}\Bigr)=t,
\end{equation}
which exists because the left side increases continuously from $\cp{G}$ to $1$.

\begin{theorem}[the one-call value]\label{thm:onecall}
For every finite group $G$ and every $t\in[0,1]$, $\Vq{1}{t}=\cG{G}{t}$. For $t>\cp{G}$ the value is attained by the coherent test with the mint repeated until its label lies in $D_{t}=\{\lambda:\cG{G}{t}+1/\dimirr{\lambda}^{2}\le1\}$. For $\cp{G}\le t\le\cp{G}+\frac34(1-\wone{G})$ the value is linear,
\begin{equation}\label{eq:cG-linear}
\cG{G}{t}=\frac{t-\cp{G}}{1-\wone{G}}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of the lower bound]
Repeating the mint until its label lies in a set $D$ replaces $\Pl{G}$ by the conditional measure $\Pl{G}(\cdot\mid D)$. The proof of \cref{thm:advantages} computes the acceptance probabilities conditional on the label. They are $T_{\lambda}(R)=\dimirr{\lambda}^{-1}\sum_{a}\Fid{\lambda}{a}{\Mfw{R}}^{2}$ for $\beta=0$, and at most $1/\dimirr{\lambda}^{2}$ for $\beta=1$. Dropping the leaks and using $T_{\lambda}\le1$ outside $D$, we obtain
\begin{equation*}
\mathrm{Adv}\ \ge\ \frac{1}{\Pl{G}(D)}\Bigl(\Tbar{R}-\Pl{G}(D^{c})-\sum_{\lambda\in D}\frac{\Pl{G}(\lambda)}{\dimirr{\lambda}^{2}}\Bigr).
\end{equation*}
For $D=D_{t}$, the definition \eqref{eq:cG} reads
\begin{equation*}
\Pl{G}(D_{t}^{c})+\sum_{\lambda\in D_{t}}\Pl{G}(\lambda)\Bigl(\cG{G}{t}+\frac{1}{\dimirr{\lambda}^{2}}\Bigr)=t.
\end{equation*}
Inserting it, the right side of the previous display is at least $\cG{G}{t}$ whenever $\Tbar{R}\ge t$. If $\cG{G}{t}\le\frac34$, then $D_{t}$ is the set of labels of dimension at least two. In that case $\Pl{G}(D_{t}^{c})=\wone{G}$ and $\sum_{\lambda\in D_{t}}\Pl{G}(\lambda)/\dimirr{\lambda}^{2}=\cp{G}-\wone{G}$, so \eqref{eq:cG} becomes \eqref{eq:cG-linear}.
\end{proof}

The upper bound is proved in \cref{app:onecall}. It uses the ensemble of \cref{thm:B}, transported to the right index. A hidden unitary of prescribed trace on the right index, followed by the exact preaction and a hidden gauge, becomes after averaging a depolarising channel on the right index followed by an exact call. The data-processing inequality, together with the operator inequality $\sigma\le d^{2}\,\mathcal{T}(\sigma)$ for the complete depolarisation $\mathcal{T}$ of a $d$-dimensional factor, then bounds every strategy label by label.

Under the hypothesis of \cref{thm:610} with $\delta<\frac34$, and for distinguishers that may repeat the mint, \cref{thm:onecall} sharpens the decision-to-search theorem to
\begin{equation}\label{eq:610-sharp}
\Tbar{R}\le\cp{G}+(1-\wone{G})\,\delta
\end{equation}
for every admissible in-place implementation. Indeed, the function $\cG{G}{\cdot}$ is increasing, so $\cG{G}{\Tbar{R}}\le\delta<\frac34$ forces $\Tbar{R}$ into the linear range of \eqref{eq:cG-linear}. The upper bound shows that no one-call reduction can derive $\Tbar{R}\le\cp{G}+\gamma\delta$ from indistinguishability with advantage $\delta$ for any $\gamma<1-\wone{G}$. The theorem is the distinguishing companion of \cref{thm:B}. In extraction the forward circuit competes with a guess worth $1/\dimirr{\lambda}^{2}$, and in distinguishing the same number is the subtracted baseline. For $S_{n}$ the factor $1-\wone{S_{n}}=1-2/n!$ is negligible, so the coherent chain is optimal for one call up to lower-order terms.

\section{Discussion}\label{sec:discussion}

In this work, we showed that losses observed in \cite{BNZ25} disappear when implementations are scored by a gauge-invariant two-point overlap. We also proved that the canonical one-query circuit is minimax optimal among one-query algorithms, and that under the usual one-point promise a single query provably loses exactly a square, so the squares come from the promise rather than from the circuit. It remains open whether agreement of density $\delta$ on a generating set can be amplified to fidelity close to one with $\poly(1/\delta)$ queries. Product growth in quasirandom groups \cite{Gowers08} suggests that the minimal degree of a non-trivial representation controls the answer. Another important question is to investigate whether the intrinsic square of \cref{thm:onepoint} persists for algorithms that make a constant number of queries, which would show that the one-point promise is weaker than the two-point promise for every fixed query budget. On the cryptographic side, converting an adversary that succeeds with probability $1/\abs{G}+\varepsilon$ into an in-place implementation with two-point overlap $\poly(\varepsilon)$ would close the gap left by \cref{thm:610}. It is also open whether comparisons and copies of $X$-registers, which \cref{def:hidden-index} excludes, can beat the one-call value of \cref{thm:onecall}.

\section*{Acknowledgments}

We acknowledge the use of Claude and ChatGPT to assist in proofreading and checking the manuscript and references. The author verified all AI-assisted output and takes full responsibility for all results and the manuscript.

{\small
\bibliographystyle{alphalinks}
\bibliography{refs}
}

\appendix

\section{Deferred Proofs}\label{app:proofs}

For a unitary $W$ we write $\Ad_{W}(Y)=WYW^{\dagger}$. For a channel $\mathcal{N}$ from $\Wsp$ to $\reg{\Lambda}\otimes\reg{K}\otimes\reg{J}$ we use the linear extension of the squared fidelity,
\begin{equation}\label{eq:F-channel}
\Fid{\mu}{i}{\mathcal{N}}^{2}=\bra{\Phi}\bigl(\mathrm{id}\otimes\tr_{\reg{J}}\circ\mathcal{N}\bigr)\bigl(\ket{\Omega}\bra{\Omega}\bigr)\ket{\Phi},
\end{equation}
with $\ket{\Omega}$ and $\ket{\Phi}$ as in \cref{lem:uhlmann}. For an isometry it agrees with \eqref{eq:F} by that lemma.

\subsection{Twirls and blind channels}\label{app:B}

The proof of \cref{thm:onepoint} uses two facts about channels. The first is the form of a Haar twirl.

\begin{lemma}[twirled unitaries]\label{lem:twirl}
Let $d\ge2$, $x\in\Unitary(d)$ and $V$ Haar distributed on $\Unitary(d)$. Then
\begin{equation}\label{eq:twirl}
\E_{V}\Ad_{VxV^{\dagger}}(Y)=q\,Y+(1-q)\,\tr(Y)\frac{\Id}{d},
\qquad
q=\frac{\abs{\tr x}^{2}-1}{d^{2}-1}.
\end{equation}
\end{lemma}

\begin{proof}
The average $\mathcal{T}$ commutes with every $\Ad_{W}$, so its Choi operator commutes with every $\conj{W}\otimes W$. The partial transpose on the first factor maps this commutant to the commutant of $\{W\otimes W\}$, which is spanned by the identity and the swap by Schur--Weyl duality \cite[Chapter~7]{Watrous18}. Transposing back, $\mathcal{T}(Y)=a\tr(Y)\Id+bY$ for numbers $a$ and $b$, and trace preservation gives $da+b=1$. The entanglement fidelity of $\mathcal{T}$ equals $a/d+b$. On the other hand, the entanglement fidelity of $\Ad_{VxV^{\dagger}}$ is $\abs{\tr x}^{2}/d^{2}$ for every $V$. Solving the two linear equations gives $b=q$.
\end{proof}

The second fact bounds what a channel can extract from an input it cannot see.

\begin{lemma}[blind channels]\label{lem:blind}
If a channel $\mathcal{N}$ satisfies $\mathcal{N}(Y)=\tr(Y)\,\tau$ for all $Y$ supported on a block of dimension $d$, then $\Fid{\mu}{i}{\mathcal{N}}^{2}\le1/d^{2}$.
\end{lemma}

\begin{proof}
The reduced state of $\ket{\Omega}$ on the reference is $\Id/d$, so the output in \eqref{eq:F-channel} is $(\Id/d)\otimes\tr_{\reg{J}}\tau$. Its overlap with $\ket{\Phi}$ is
\begin{equation*}
\bra{\Phi}\Bigl(\frac{\Id}{d}\otimes\tr_{\reg{J}}\tau\Bigr)\ket{\Phi}=\frac{1}{d^{2}}\sum_{j=1}^{d}\bra{\mu,j}\tr_{\reg{J}}\tau\ket{\mu,j}\le\frac{1}{d^{2}}.
\end{equation*}
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:convert}}{the in-place conversion}}\label{app:convert}

Fix $(y,h)$ and write $c=yh^{-1}$. Expand $B_{h}\ket{y,0}=\sum_{z}\ket{z}\ket{w_{z}}$, with $z$ the value of the output register, and put $p_{y,h}=\norm{w_{c}}^{2}$. After the adder, projecting $\reg{O}$ onto $c$ and applying $B_{h}^{\dagger}$ leaves $B_{h}^{\dagger}\ket{c}\ket{w_{c}}$, whose overlap with $\ket{y,0}$ is $\norm{w_{c}}^{2}$, a real non-negative amplitude. Consider the three states
\begin{equation*}
\ket{s}=\ket{y}\ket{0}\ket{0}_{\reg{O}},
\qquad
\ket{m}=\ket{y}\ket{0}\ket{c}_{\reg{O}},
\qquad
\ket{t}=\ket{c}\ket{0}\ket{0}_{\reg{O}}.
\end{equation*}
The computation above gives $\bra{m}U_{h}\ket{s}=a$ with $a=p_{y,h}$. In the same way $\bra{t}\mathrm{SWAP}\,U'_{h^{-1}}\ket{m}=b$ with $b=p_{c,h^{-1}}$. We insert $\Id=\ket{m}\bra{m}+(\Id-\ket{m}\bra{m})$ between the two stages,
\begin{align*}
\Rea\bra{t}C(h)\ket{s}
&\ge ab-\sqrt{(1-a^{2})(1-b^{2})}
&&\why{Cauchy--Schwarz}\\
&\ge\frac{(a+b)^{2}}{2}-1
&&\why{arithmetic and geometric means}.
\end{align*}
The Cauchy--Schwarz inequality is applied to the unit vectors $U_{h}\ket{s}$ and $(U'_{h^{-1}})^{\dagger}\,\mathrm{SWAP}\,\ket{t}$, whose components along $\ket{m}$ are $a$ and $b$. The map $(y,h)\mapsto(yh^{-1},h^{-1})$ is a bijection, so $\E a=\E b=p$. Jensen's inequality and \eqref{eq:lightning-averages} for $C$ then give $\Rea\Qbar{C}\ge2p^{2}-1$. If $p=1$, every matrix element equals $1$.

\subsection{Proof of the upper bound in \texorpdfstring{\cref{thm:onecall}}{the one-call theorem}}\label{app:onecall}

Write $\C[X]\cong\bigoplus_{\lambda}\reg{A}_{\lambda}\otimes\reg{B}_{\lambda}$ with the right index $\reg{A}_{\lambda}$, so that $\Rreg(h)=\bigoplus_{\lambda}\irr{\lambda}(h)\otimes\Id$, and let $\TA$ be the complete depolarisation of the right index within each label, as in \eqref{eq:challenger}. We need three elementary facts about depolarisation.

\begin{lemma}[a depolarised right index]\label{lem:depol}
Let $\sigma$ be a state on $\reg{A}\otimes\reg{E}$ with $\dim\reg{A}=d$, let $\mathcal{T}(\sigma)=(\Id/d)\otimes\tr_{\reg{A}}\sigma$, and let $\Nz{a}=a\,\mathrm{id}+(1-a)\mathcal{T}$. Then
\begin{equation}\label{eq:depol}
\sigma\le d^{2}\,\mathcal{T}(\sigma),
\qquad
\tfrac12\norm{\sigma-\mathcal{T}\sigma}_{1}\le1-\frac{1}{d^{2}},
\qquad
\Nz{a}(\sigma)-\Nz{a}(\mathcal{T}\sigma)=a\,(\sigma-\mathcal{T}\sigma).
\end{equation}
\end{lemma}

\begin{proof}
The $d^{2}$ Weyl--Heisenberg unitaries $W_{j}$ form a unitary $1$-design, so
\begin{equation*}
d^{2}\,\mathcal{T}(\sigma)=\sum_{j=1}^{d^{2}}(W_{j}\otimes\Id)\,\sigma\,(W_{j}\otimes\Id)^{\dagger}\ \ge\ \sigma,
\end{equation*}
since the term with $W_{j}=\Id$ is $\sigma$ and the others are positive. For a projector $P$ this gives $\tr(P(\sigma-\mathcal{T}\sigma))\le(1-1/d^{2})\tr(P\sigma)\le1-1/d^{2}$, and the trace distance is the maximum of the left side over $P$. The last identity in \eqref{eq:depol} uses $\mathcal{T}^{2}=\mathcal{T}$.
\end{proof}

\begin{proof}[Proof of the upper bound in \cref{thm:onecall}]
Let $t>\cp{G}$, put $c=\cG{G}{t}$ and $T_{\lambda}=\min(1,c+1/\dimirr{\lambda}^{2})$. Consider the implementations
\begin{equation*}
R_{U,V}(h)=(V\otimes\Id)\,\Rreg(h)\,(U\otimes\Id),
\qquad
U=\bigoplus_{\lambda}W_{\lambda}D_{\lambda}W_{\lambda}^{\dagger},
\qquad
V=\bigoplus_{\lambda}V_{\lambda},
\end{equation*}
acting on the right index, where $D_{\lambda}$ is diagonal with $\abs{\tr D_{\lambda}}^{2}=\dimirr{\lambda}^{2}T_{\lambda}$ and the unitaries $W_{\lambda}$ and $V_{\lambda}$ are Haar distributed and independent. By Schur's lemma,
\begin{equation*}
\E_{h\in G}R_{U,V}(h)\Rreg(h)^{\dagger}=(V\otimes\Id)\bigoplus_{\lambda}\frac{\tr U_{\lambda}}{\dimirr{\lambda}}\Id.
\end{equation*}
Every instance therefore has two-point overlap $T_{\lambda}$ on the label $\lambda$, and $\Tbar{R}=t$ by \eqref{eq:cG}.

Fix a one-call reduction. The challenger maps labels to labels, and so do public operations and calls to these implementations. The state of the challenged register $j$ after the challenger is therefore block diagonal in its label, with some label distribution $w_{\lambda}$. If no call targets register $j$ after the challenger, the advantage is zero, because all later operations commute with $\Rreg(h)$ on register $j$ and $\Chal{1}=\TA\circ\Chal{0}$ by \eqref{eq:challenger}.

Suppose that the call is to $\CR$ and targets register $j$. It applies $U$ on the right index, the exact controlled preaction, and then $V$. The acceptance probabilities are affine in $\Ad_{U}$. For $\dimirr{\lambda}\ge2$, \cref{lem:twirl}, tensored with the identity on everything else, shows that the average of $\Ad_{W_{\lambda}D_{\lambda}W_{\lambda}^{\dagger}}$ over $W_{\lambda}$ is $\Nz{a_{\lambda}}$ on $\reg{A}_{\lambda}$, with
\begin{equation*}
a_{\lambda}=\frac{\dimirr{\lambda}^{2}T_{\lambda}-1}{\dimirr{\lambda}^{2}-1}.
\end{equation*}
The states just before the call satisfy $\rho_{1}'=\TA(\rho_{0}')$, since the operations in between commute with the right action. With $\rho_{0}'=\bigoplus_{\lambda}w_{\lambda}\sigma_{\lambda}$ and $\Nz{}=\bigoplus_{\lambda}\Nz{a_{\lambda}}$, \cref{lem:depol} gives
\begin{equation*}
\Nz{}(\rho_{0}')-\Nz{}(\rho_{1}')=\bigoplus_{\lambda}w_{\lambda}a_{\lambda}\bigl(\sigma_{\lambda}-\TA\sigma_{\lambda}\bigr).
\end{equation*}
Everything after this point is a channel that does not depend on $\beta$. Labels of dimension one contribute nothing, because $\TA$ acts trivially on them. By the data-processing inequality, the averaged advantage satisfies
\begin{align*}
\E\,\mathrm{Adv}
&\le\sum_{\lambda:\,\dimirr{\lambda}\ge2}w_{\lambda}\,\abs{a_{\lambda}}\Bigl(1-\frac{1}{\dimirr{\lambda}^{2}}\Bigr)
&&\why{trace distance bound of \eqref{eq:depol}}\\
&=\sum_{\lambda:\,\dimirr{\lambda}\ge2}w_{\lambda}\Bigl\lvert T_{\lambda}-\frac{1}{\dimirr{\lambda}^{2}}\Bigr\rvert
&&\why{definition of $a_{\lambda}$}\\
&\le c
&&\why{$T_{\lambda}\le c+1/\dimirr{\lambda}^{2}$ and $\textstyle\sum_{\lambda}w_{\lambda}\le1$}.
\end{align*}
If the call is to $\CR^{\dagger}$, the hidden unitary before the exact call is $V^{\dagger}$, whose average is $\Nz{0}=\TA$, and the same argument bounds the advantage by zero. Every instance has $\Tbar{R}\ge t$, so $\Vq{1}{t}\le c$.
\end{proof}

\end{document}